\documentclass[11pt]{article}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\definecolor{sea}{RGB}{0,97,95}
\definecolor{rust}{RGB}{163,62,21}
\usepackage[hidelinks]{hyperref}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\CM}{CM}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\arcosh}{arcosh}

\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathbb H}
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\dd}{\mathrm d}
\newcommand{\wh}{W_{\mathrm H}}
\newcommand{\we}{W_{\mathrm E}}
\title{Berger masses, Cayley--Menger determinants and cross-ratios in the geometry of tensor prices}
\author{Esther Notik\thanks{ORCID 0009-0005-4076-6531.}}
\date{17 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The claimed proofs of VP $\ne$ VNP by Anthropic and by OpenAI price tensors by placing their indices at the points of a metric space. They impose conditions on these prices that look new and ad hoc when read in those manuscripts: a quadrilateral inequality, a contracting hypothesis on binary matrices, a flat hypothesis, a shared-bit price equal to a mean width, and conditions on barycentres. We show that each of these is a classical object of distance geometry when read through Berger's universal space and its weighted points: a value of one quadratic form on mass distributions, a Cayley--Menger determinant, a cross-ratio, a moment of inertia or a Crofton measure. For binary matrix quadrilaterals, a signed mass gives both a Cayley--Menger factor and a scaled Ptolemy defect. We give a minimal five-point obstruction to Euclidean realization of the square root of rank. In a second application, we compare Euclidean mean width with hyperbolic half-perimeter. For a strictly convex hyperbolic quadrilateral whose six lengths admit a Euclidean realization, the difference equals a single Euclidean cut weight and has a positive cubic lower bound. An example shows that the two realized configurations can both be planar. We distinguish these geometric statements from the existence of compatible spectral prices.
\end{abstract}

\section{Questions and dependencies}
The manuscripts of Anthropic \cite{ant} and OpenAI \cite{open,circuit} connect claims about VP and VNP to the cost of placing tensor indices at sites in a metric space. We take the relevant spectral statements as hypotheses when interpreting geometry. This paper gives no circuit lower bound and does not verify either complexity proof.

\paragraph{Contribution.} The two proofs impose conditions on prices that look new and ad hoc when read in the manuscripts: a quadrilateral inequality, a ``contracting'' bound on averages over $0/1$ matrices, a ``flat'' hypothesis, a shared-bit price equal to a mean width, ``ports'' defined by Poincar\'e-type inequalities, and barycentres. This note gives them a geometric explanation. Each is a classical object of distance geometry, read through Berger's universal space and its masses (Section~3): a value of one quadratic form on mass distributions, a Cayley--Menger determinant, a cross-ratio, a moment of inertia, or a Crofton measure. The dictionary below is the main content of the note. It makes the conditions natural, shows which of them are Euclidean facts and which are about curvature, and isolates the one question that geometry alone cannot settle (Section~6).

\begin{center}\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.34\linewidth}p{.52\linewidth}r@{}}
\hline
Condition in the proofs & Classical geometry & Section\\ \hline
Quadrilateral inequality for prices \cite[Lemma C.4(b)]{ant} & Berger's form at the masses $(1,-1,1,-1)$; for the quadrilaterals of the proof, the first Cayley--Menger factor, and Ptolemy's inequality for a cross-ratio & 4, 5\\
Contracting hypothesis \cite[Definition 2.1]{ant} & Average quadrilateral slack of the $\F_2$-quadrilaterals; Fourier coefficients of the squared distance at characters, which are mass systems & 4, 6\\
Flat hypothesis \cite{ant} & Schoenberg's criterion: the form is nonnegative on masses of weight zero & 3\\
The equality price $\sqrt{\rk}$ and \cite[Remark D.3]{ant} & Masses of weight zero with negative squared length; an explicit five-point Cayley--Menger certificate & 6\\
Shared-bit price $=$ mean width \cite[Theorem 1.1]{open} & Dihedral angles from Cayley--Menger cofactors; Crofton measure of separating cuts; bounded below by any moment of inertia & 7, 9\\
Barycentres and variance \cite[Lemma C.4(c)]{ant}; ports \cite{circuit} & Berger's barycentre and Lagrange's moment of inertia (the form at weight one); their $\cat$ defect & 3, 8\\
$\cat$ price spaces (both) & Curvature seen by masses: the inertia defect, zero in flat space and, for non-collinear masses, positive under negative curvature; hyperbolic shared-label data as the Cayley--Klein test case & 8, 9\\ \hline
\end{tabular}
\end{center}

Two questions guide the exposition. Which constraints on the site distances can be seen by testing signed masses? Which additional data are required to compare the costs of sharing a label? A basic distinction is that a wire metric need not embed in Hilbert space. A second is that even identical wire distances can support different geometric cut measures.

\paragraph{Scope and limitations.} The note gives no new lower bound and does not verify the claimed proofs. It explains the conditions; it does not show that they hold. It does not decide whether the contracting hypothesis holds, or whether hyperbolic prices exist.

\section{What a tensor price measures}
Fix the tensor field $k$. The sites label the factors of a tensor. A shared label $\Delta_I(q)$ is the sum of the $q$ basis tensors with the same index at every site of $I$, padded by trivial factors elsewhere. A two-site label is a wire. Products group all local factors at each site.

\subsection{Prices on binary matrices}
A spectral point $F$ is normalized on the unit, multiplicative on products, additive on sitewise block sums and monotone under restrictions by local linear maps \cite{strassen}. Following \cite[Definition 2.1 and Appendix C]{ant}, write $F(\Delta_{\{x,y\}}(q))=q^{d(x,y)}$. A price metric in that convention is a pointwise limit of nonnegative multiples of such wire pseudometrics. Logarithms below are to base two. For example, a flattening of rank at most $r$ across a cut permits a factorization through two hubs. The wire network in \cite[(2.3)]{ant} gives
\[
 \log F(T)\le\sum_x d(x,h_x)\log n_x+d(h_1,h_2)\log r ,
\]
where $h_x$ is the hub on the side of $x$ and $n_x$ its local dimension. Each hub contracts its incident wires with the corresponding factor of the rank decomposition.

Put $G=\Mat_n(\F_2)$, independently of $k$, and let $\rho(j)^2$ be the mean of $d(A,A+B)^2$ for uniform $A$ and independently uniform rank-$j$ matrix $B$. The contracting hypothesis asks whether, for some $n\ge2$ and $0\le\delta<1$, all prices on $G$ satisfy $\rho(n)\le\delta\sqrt n\,\rho(1)$. The flat hypothesis says that every finite Euclidean configuration admits its metric as a price. The dichotomy in \cite[Theorem D.2]{ant} asserts at least one of these hypotheses. The alternatives need not be exclusive.

\subsection{Compatible Euclidean prices}
For a finite nonempty set $S$ in a real Hilbert space define
\[
 W(S)=\sqrt{2\pi}\,\E\max_{x\in S}\langle g,x\rangle ,
\]
using a standard Gaussian on the finite-dimensional linear span. This normalization gives a segment its length. The Euclidean price theorem \cite[Theorem 1.1]{open} asserts the existence, over every field, of compatible costs $H$ with
\[
 H(\Delta_I(q))=W(I)\log q,\qquad H(T)=W(S)\log F_S(T)
\]
for nonzero tensors on $S$ of positive site diameter, with $F_S$ a spectral point. Compatibility preserves the cost when unused sites are added. Applying this to wires implies the flat hypothesis, as also explained in \cite[Remark 3.17]{zhou}. This implication uses an existence theorem. A test for Euclidean embeddability by itself cannot supply a spectral point.

The extension results of \cite[Appendix C]{ant} and \cite[Theorem 4.3]{open} motivate the use of $\cat$ spaces. In particular, we use the quadrilateral inequality and barycenter comparison. These are necessary geometric tests within the cited frameworks.

\section{Berger's universal space and the distance form}
\paragraph{Berger's universal space.} Let $E$ be a real affine space of dimension $n$. Its universal space \cite[Section 3.1]{berger} is the vector space $\widehat E=U_E=\operatorname{Aff}(E,\R)^*$, of dimension $n+1$, with the linear form $w(u)=u(1)$, the \emph{weight}. The evaluation functional $j(x)$ of a point has weight one, and $j$ identifies $E$ with the affine hyperplane $\{w=1\}$, which does not pass through $0$. The vectors of weight zero form the hyperplane $\vec E$, the translations of $E$. A vector of weight $w\ne0$ is the weighted point $w\,j(x)$ for a unique $x\in E$.

\paragraph{The projective completion.} The projective completion of $E$ is the projective space $P(\widehat E)$ of lines through $0$ in $\widehat E$, of dimension $n$ \cite[Section 5.3]{berger}. A point $x$ becomes the line through $j(x)$; the lines inside $\vec E$ form the hyperplane at infinity $P(\vec E)$, so $P(\widehat E)=E\cup P(\vec E)$. The projective space is not a subset of $\widehat E$ but the space of its lines: the vectors of $\widehat E$ are homogeneous coordinates of projective points, and the weight is the homogenizing coordinate. Masses, barycentres and points at infinity therefore live in one vector space.

\paragraph{Masses and the distance form.} A signed mass vector $\lambda$ on a finite list of points maps to $\sum_i\lambda_i j(x_i)\in\widehat E$, whose weight is $w=\sum_i\lambda_i$. At weight zero this is a vector of $\vec E$; at weight $w\ne0$ it is the point of weight $w$ at the barycentre.

For a symmetric hollow table $D$ of nonnegative numbers, define
\[
 q_D(\lambda)=-\tfrac12\lambda^\top D\lambda .
\]
The points need not lie in a Euclidean space. We usually take for them the parties of a tensor and put $D_{ij}=d(i,j)^2$ for a price $d$. This definition on the coefficient space needs no Euclidean realization.

\begin{lemma}[Lagrange--Leibniz]
If $D_{ij}=\|x_i-x_j\|^2$ in Euclidean space, then
\[
 q_D(\lambda)=\left\|\sum_i\lambda_i x_i\right\|^2-w\sum_i\lambda_i\|x_i\|^2.
\]
\end{lemma}
\begin{proof}
Expand the squared distances about any origin. The two diagonal terms together contribute $-w\sum_i\lambda_i\|x_i\|^2$ and the mixed term gives the squared norm.
\end{proof}
At weight zero the form factors through the free vector. At weight one it is minus the signed moment of inertia about the barycenter. The latter information can be lost under the map to $U_E$. A unit mass at zero and half-masses at $-1,1$ have the same image but give $0,-1$.

Schoenberg's criterion \cite{schoenberg} says that $D$ is a Euclidean squared-distance table exactly when $q_D$ is positive semidefinite on weight-zero vectors. Indeed in the basis $e_i-e_0$, $1\le i\le m$, the Gram matrix is $G_{ij}=(D_{0i}+D_{0j}-D_{ij})/2$. A Gram factorization realizes the distances, and the least dimension equals the rank. Bordering by the weight functional and subtracting the row and column of site zero gives
\[
 \CM(D)=\det\begin{pmatrix}0&\mathbf1^\top\\\mathbf1&D\end{pmatrix}
 =(-1)^{m+1}2^m\det G .
\]
For a Euclidean simplex $\det G=(m!)^2 V^2$. A sign check on the full determinant alone is insufficient in general. For a price that does not come from Euclidean points, $q_D$ with $D=d^2$ is negative on some weight-zero masses, which would be ``vectors of negative squared length''. In this sense $q_D$ measures how far a price is from Euclidean.

In $P(\widehat E)$ the lines of $\vec E$ form the hyperplane at infinity. On $\vec E$ the distance form is the Euclidean inner product, and its isotropic cone, a conic at infinity, is the absolute of Euclidean geometry, a degenerate Cayley--Klein case. The nondegenerate case, hyperbolic geometry, is taken up in Section~9.

\section{The quadrilaterals in the contraction argument}
Write $h_1=(1,-1,1,-1)$. Direct expansion gives
\[
 q_D(h_1)=d_{12}^2+d_{23}^2+d_{34}^2+d_{41}^2-d_{13}^2-d_{24}^2 .
\]
Its nonnegativity is the $\cat$ quadrilateral inequality \cite{berg}. In Euclidean space it vanishes exactly when the diagonals have the same midpoint.

\paragraph{The $\F_2$-quadrilaterals.} Anthropic's parties are the $n\times n$ matrices with entries in $\F_2=\{0,1\}$, added modulo two. For matrices $A,X,Y$ the four matrices
\[
 1=A,\qquad 2=A+X,\qquad 3=A+X+Y,\qquad 4=A+Y
\]
form a quadrilateral whose consecutive vertices differ by $X$ or by $Y$. Since $X+X=0$ over $\F_2$, both diagonals differ by the same matrix, $X+Y$. These are the quadrilaterals that the proof of \cite[Theorem D.2]{ant} averages; we call them $\F_2$-quadrilaterals. A price on $\Mat_n(\F_2)$ gives them six distances, but the matrices are not points of a Euclidean space. For a translation-invariant table the opposite sides agree and both diagonals have the same length. This symmetry need not hold for an individual unaveraged price.

\begin{proposition}
For sides $a,b,a,b$ and diagonals $e,e$, set $h_2=(1,1,-1,-1)$, $h_3=(1,-1,-1,1)$. The three forms $q_i=q_D(h_i)$ equal
\[
 2(a^2+b^2-e^2),\quad 2(b^2+e^2-a^2),\quad 2(a^2+e^2-b^2),
 \qquad 2\CM(D)=q_1q_2q_3 .
\]
The table is Euclidean exactly when all three are nonnegative.
\end{proposition}
\begin{proof}
The $h_i$ are orthogonal eigenvectors of $D$, as follows by multiplication. They span the weight-zero space, so the form is diagonal in this basis. The basis change from the anchored basis has determinant of absolute value four. Thus $\det G=q_1q_2q_3/16$, giving the claim.
\end{proof}

For the averaging step, choose $A$ uniformly and $(X,Y)$ uniformly among pairs of ranks $j,1$ with $\rk(X+Y)=j+1$. This transversality condition is essential. The three marginal laws are uniform on the indicated ranks by left and right invertible changes of basis. Translation by a fixed matrix preserves the law of $A$. Thus the mean $\bar q_j$ of the first slack, without any invariance assumption on $d$, equals
\[
 2\big(\rho(j)^2+\rho(1)^2-\rho(j+1)^2\big),\qquad
 \rho(n)^2=n\rho(1)^2-\tfrac12\sum_{j=1}^{n-1}\bar q_j .
\]
Consequently contraction asks for a uniform lower bound $2(1-\delta^2)n\rho(1)^2$ on the sum of these means. At equality in the uncontracted bound every sampled slack vanishes. The further rigidity argument identifying squared distances with ranks uses \cite[Appendix D, Steps 2--7]{ant}.

\section{Metric and projective cross-ratios}
When $d_{13}d_{24}>0$, put
\[
 c_1=\frac{d_{12}d_{34}}{d_{13}d_{24}},\qquad c_2=\frac{d_{14}d_{23}}{d_{13}d_{24}} .
\]
Ptolemy's inequality reads $c_1+c_2\ge1$ and holds in $\cat$ spaces \cite{ptolemy}. For four distinct complex numbers the cross-ratio
$\chi=(z_1-z_2)(z_3-z_4)/((z_1-z_3)(z_2-z_4))$
has $|\chi|=c_1$ and $|1-\chi|=c_2$. Equality means $\chi\in[0,1]$, allowing a generalized circle, including a line, with the prescribed separation of the pairs.

\begin{proposition}
Under the symmetry assumptions of Proposition 2 with $e>0$,
\[
 c_1+c_2-1=\frac{q_D(h_1)}{2e^2}.
\]
For $a,b>0$ equality gives the distance table of a rectangle and $\chi=a^2/e^2$ in its planar realization.
\end{proposition}
\begin{proof}
The ratios are $a^2/e^2,b^2/e^2$. Equality is $e^2=a^2+b^2$, realized by the rectangle with consecutive sides $a,b$.
\end{proof}
Strict inequality only excludes that particular cyclic order. For example $a^2=2$, $b^2=e^2=1$ describes a square in a different order. The dimensionless defect loses the factor $2e^2$ needed in the average of Section 4. In the Klein disk another cross-ratio enters through the absolute conic. The distance is half the absolute logarithm of the cross-ratio with the chord endpoints, in the ordering giving the Hilbert metric. General projective maps need not preserve the absolute or the prices.

\section{Characters and the square root of rank}
For $G=\Mat_n(\F_2)$ let $\chi_C(B)=(-1)^{\operatorname{tr}(C^\top B)}$. Use unnormalized Fourier coefficients $\widehat f(C)=\sum_B\chi_C(B) f(B)$.
\begin{proposition}
For any pseudometric $d$ on $G$ put $\phi(B)=\E_A d(A,A+B)^2$. For $C\ne0$,
\[
 q_{d^2}(\chi_C)=-\tfrac12 |G|\widehat\phi(C).
\]
For the invariant table $D_{XY}=\phi(X+Y)$, one has $\CM(D)=-|G|\prod_{C\ne0}\widehat\phi(C)$.
\end{proposition}
\begin{proof}
In the double sum use $Y=X+B$ and $\chi_C(X)\chi_C(Y)=\chi_C(B)$. In the invariant case the orthonormal character basis diagonalizes the table. Only the constant character couples to the border, giving a two by two block of determinant $-|G|$.
\end{proof}
For $\phi=\rk$, the coefficients indexed by ranks $1,2,\ldots,n$ are $(-3,1)$ for $n=2$, $(-43,5,-3)$ for $n=3$, and $(-2619,133,-27,21)$ for $n=4$, by finite summation. A positive entry violates the weight-zero criterion. Here and below the distance is the \emph{square root} of rank.

\begin{proposition}[A minimal witness]
Five points suffice to obstruct Euclidean realization of $\sqrt{\rk(X-Y)}$ on $\Mat_n(\F_2)$ for each $n\ge2$. Every subset with at most four points is Euclidean.
\end{proposition}
\begin{proof}
In the upper left block take $P_0=0,P_1=E_{11},P_2=E_{12},P_3=E_{21},P_4=E_{12}+E_{21}$. Direct evaluation gives
\[
 D=(\rk(P_i-P_j))_{ij}=
 \begin{pmatrix}0&1&1&1&2\\1&0&1&1&2\\1&1&0&2&1\\1&1&2&0&1\\2&2&1&1&0\end{pmatrix},
 \qquad q_D(-1,-1,2,2,-2)=-1 .
\]
Geometrically, both cycles $P_iP_2P_4P_3$, $i=0,1$, would be unit squares. Their fourth vertices would have to coincide although $d(P_0,P_1)=1$.

For minimality take \emph{any} four-point metric $D$, here rank distance itself. Set $S_{ij|kl}=D_{ij}+D_{kl}$ and $M=\max S$. Assign to the split $ij|kl$ weight $(M-S_{ij|kl})/2$, and to singleton $i$ weight
\[
 p_i=\tfrac12\left(\sum_{j\ne i}D_{ij}-M\right).
\]
The triangle inequality makes $p_i\ge0$. Substitution gives $D_{ij}$ as the sum of weights separating $i,j$. Each split of weight $w$ is realized by a coordinate taking values $0,\sqrt w$ on its two sides. Thus $\sqrt D$ is Euclidean. Smaller sets follow by restriction.
\end{proof}
The four-point construction is the elementary four-point case of cut-metric theory \cite{dl}. The witness obstructs Hilbert geometry. An isometric embedding into a complete $\cat$ space is given in \cite[Proposition 3.2]{hex}, using the orthoscheme construction of \cite{hks}. Thus the witness alone does not disprove price realizability.

\subsection{The Hilbert ceiling}
Write $M=\Mat_{m\times n}(\F_q)$, $k_0=\min(m,n)$, and $K_j=(1-q^{-j})/(1-q^{-1})$. For a Hilbert-valued map $f$ let $L_j(f)$ be the average squared increment at rank $j$.

\begin{lemma}[Kurihara, specialized to the bilinear forms graph]
For $1\le j\le k_0$, $L_j(f)\le K_j L_1(f)$.
\end{lemma}
\begin{proof}
Apply \cite[Proposition 4.2]{kuri} to the graph with adjacency given by rank-one difference. Its graph distance is rank by rank subadditivity and decomposition into rank-one terms. To identify the first nonconstant eigenvalue, average a character indexed by a rank-$t$ matrix over rank-one increments $uv^\top$ with $u,v$ uniform nonzero. The average is $1-c(1-q^{-t})$ for a positive constant $c$ independent of $t$, by first averaging over $v$ and testing whether $C^\top u=0$. It is largest off the constants at $t=1$. For a rank-one character, averaging instead over rank-$j$ increments gives $1-c'(1-q^{-j})$ by the same calculation with the roles exchanged, since invertible row and column actions are transitive on each rank. The required ratio is $K_j$. Use a nontrivial additive character of $\F_q$ and note that the finite image of $f$ spans a finite-dimensional space.
\end{proof}
\begin{theorem}[Distortion of the square-root metric]
The minimum Hilbert distortion squared of $\sqrt{\rk(A-B)}$ is $k_0/K_{k_0}$.
\end{theorem}
\begin{proof}
Scale an embedding to be noncontracting. Then $k_0\le L_{k_0}\le K_{k_0} L_1$ gives the lower bound. Map $A$ to the tuple of standard unit vectors $(e_{Av})_{v\in\F_q^n}$, scaled by $1/\sqrt{2q^n(1-q^{-1})}$. The squared distance at rank $j$ is $K_j$, since a fraction $q^{-j}$ of the inputs are in the kernel. The quotient $K_j/j$ decreases with $j$, being the mean of the first $j$ powers of $q^{-1}$. This proves attainment.
\end{proof}
This deduction concerns the square-root metric. The underlying distance-regular graph results are due to \cite{cgi,kuri}. For the binary ceiling and the following contraction criterion see \cite[Proposition 3.1 and Corollary 3.3]{hex}.
\begin{corollary}
Over a fixed tensor field, a uniform Hilbert distortion $D<\sqrt{n/(2-2^{1-n})}$ for prices at some binary size $n\ge2$ implies contraction. Subject to the rigidity conclusion of \cite[Appendix D]{ant}, contraction is equivalent to failure of $\sqrt{\rk}$ to be a price at some size $n\ge2$.
\end{corollary}
\begin{proof}
Apply Lemma 6 to noncontracting embeddings after identifying zero-distance sites. This gives $\rho(n)^2\le D^2 K_n\rho(1)^2$. For the equivalence, a square-root rank price at every size attains the uncontracted ratio everywhere. Conversely failure of contraction yields such a price at each size at least three by the cited rigidity argument. Restriction to a two by two block supplies the remaining size.
\end{proof}

\section{Euclidean shared labels and inertia}
The normalized width $W$ is the first intrinsic volume. The polytope formula \cite{schneider} sums edge lengths weighted by exterior angles. For a nondegenerate tetrahedron of edge lengths $\ell_{ij}$ and interior dihedral angles $\theta_{ij}$,
\[
 W=\frac{1}{2\pi}\sum_{i<j}\ell_{ij}(\pi-\theta_{ij}),\qquad
 \cos\theta_{ij}=\frac{C_{kl}}{\sqrt{C_{kk}C_{ll}}}
\]
where $k,l$ are complementary to $i,j$ and $C$ is the cofactor matrix of the bordered Cayley--Menger matrix, using its site indices. To see the sign, let $\lambda_i$ be affine barycentric coordinates. The site block of the inverse bordered matrix has entries $-\nabla\lambda_i\cdot\nabla\lambda_j/2$. Indeed its column $j$ has site coefficients $b_i$ summing to zero and $\sum_i b_i\|x-x_i\|^2$ plus a constant takes values $\delta_{ij}$ at the vertices, hence equals $\lambda_j(x)$. Taking gradients gives $\sum_i b_ix_i=-\nabla\lambda_j/2$. Applying the linear part of $\lambda_i$ gives the block identity. The gradients are inward normals and the determinant is positive. This proves the formula.

For coplanar sites $W$ is half the hull perimeter, by integrating the projected range. Collinear sites give the diameter. For a regular unit tetrahedron the formula yields $3(\pi-\arccos(1/3))/\pi$.

\begin{proposition}[Width and projected inertia]
For any probability distribution on $S$ with covariance $\Sigma$,
\[
 W(S)\ge \sqrt{2\pi}\,\E\sqrt{g^\top\Sigma g}.
\]
In the plane the right side is $\pi$ times the circular average of $\sqrt{u^\top\Sigma u}$ over unit directions $u$. For positive diameter, equality holds precisely for a segment hull with mass $1/2$ at each endpoint.
\end{proposition}
\begin{proof}
By Gaussian symmetry $W$ is $\sqrt{2\pi}/2$ times the expected projection range. A scalar variable in $[a,b]$ has variance at most $(b-a)^2/4$, by taking squared deviations about the midpoint. Equality for $a<b$ requires equal endpoint masses. A generic projection separates all distinct sites. Equality almost everywhere therefore forces two support sites with equal masses. Any other site outside their segment enlarges the range on an open set of directions. The converse follows by substitution. In dimension two the Gaussian radius has mean $\sqrt{\pi/2}$ and is independent of direction.
\end{proof}

\section{The inertia defect}
Let $x_i$ be points in a complete $\cat$ space, with $m_i\ge0$ and $\sum_i m_i=1$. Define
\[
 P=\tfrac12\sum_{i,j}m_i m_j d(x_i,x_j)^2,\qquad
 \Var=\min_z\sum_i m_i d(z,x_i)^2,\qquad \mathcal D=P-\Var .
\]
The minimum is attained at the barycenter $b$. Only $P$ is determined a priori by the finite distance table.
\begin{proposition}
One has $\Var\le P\le2\Var$, with both constants sharp.
\end{proposition}
\begin{proof}
Sturm's variance inequality \cite{sturm} gives $\sum_i m_i d(z,x_i)^2\ge\Var+d(z,b)^2$. Average over $z=x_j$ to get $2P\ge2\Var$. For the other direction use $d(x_i,x_j)^2\le2d(x_i,b)^2+2d(b,x_j)^2$. Euclidean space gives equality on the left. On the tips of a unit star with $k\ge2$ equally weighted arms the center minimizes by symmetry, $\Var=1$ and $P=2(1-1/k)$.
\end{proof}
For three unit arms the tip distances equal those of a Euclidean equilateral triangle of side two. The defects are $1/3$ and zero. A choice of ambient space matters. Likewise the specific spectral tripod discussed in \cite{zhou} and the Euclidean triangle need not give identical shared-label prices. A wire table alone does not select the spectral extension.

For four equal masses let $S$ be the sum of squared side lengths and $e,f$ the diagonals. Then
\[
 \frac S8-\Var=\frac{S-e^2-f^2}{16}+\mathcal D .
\]
This separates the observable quadrilateral slack from the dependence on the ambient barycenter. In particular, for $d=\sqrt{\rk}$ on a transversal quadrilateral the slack vanishes.

\begin{proposition}[Local curvature expansion]
In a smooth Riemannian manifold work in a sufficiently small strongly convex normal neighborhood with Fr\'echet mean $b$. Write $v_i=\log_b x_i$, $r=\max_i\|v_i\|$, and let $\mathcal R_b$ be the curvature bilinear form on bivectors, positive on a round sphere. Set $T_{ijk}=(v_j-v_i)\wedge(v_k-v_i)$. For configurations shrinking in a fixed compact normal neighborhood,
\[
 \mathcal D=-\frac1{18}\sum_{i,j,k}m_i m_j m_k
 \mathcal R_b(T_{ijk},T_{ijk})+O(r^5).
\]
Equivalently the coefficient is $-2/9$ times the weighted sum of sectional curvature times squared \emph{tangent} triangle area. A zero bivector contributes zero.
\end{proposition}
\begin{proof}
The mean equation gives $\sum_i m_i v_i=0$. The normal-coordinate expansion \cite[Section 3.3]{pennec}, in our sign convention, is
\[
 d(x_i,x_j)^2=\|v_i-v_j\|^2-\tfrac13
 \mathcal R_b(v_i\wedge v_j,v_i\wedge v_j)+O(r^5).
\]
Compact local control of the smooth expansion makes the remainder uniform. The Euclidean term gives $\Var$. In the triple average expand $T_{ijk}=v_i\wedge v_j+v_j\wedge v_k+v_k\wedge v_i$. Every mixed term vanishes by the mean equation. The three diagonal terms contribute equally, giving the coefficient. Finally $\|T_{ijk}\|/2$ is the tangent area.
\end{proof}
For a noncollinear fixed shape scaled down in strictly negative curvature the leading term is positive. Collinear data may have zero defect even in negative curvature. A general equivalence between the sign of the exact defect and the pointwise curvature would require additional assumptions.

\section{Hyperbolic shared-label data}
For the curvature $-1$ plane use the invariant Crofton measure on unoriented geodesics, normalized so that the mass separating a pair is its distance \cite{robertson}. Let $\wh(S)$ be the mass of geodesics splitting a finite set. Almost every splitting line crosses the boundary of the hull twice, so $\wh$ is half the intrinsic hull perimeter. For a segment take its length. In the Klein disk these cuts are ordinary affine cuts of the coordinates.

\subsection{What the cut model proves}
On a fixed finite set, write $\delta(I)$ for the weight of cuts meeting both sides of $I$. This is a cut diversity \cite{bt}. It lies between the diameter of $I$ and the length of every spanning tree, since every splitting cut separates an edge of such a tree. A cut splitting a triple separates two pairs, giving half the triangle perimeter after integration. For intersecting $I,J$ the indicator of a split is submodular on $I,J$, as seen by considering whether it splits their intersection. If $P_{ij}=d(i,j)$ here and $x_i\ge0$, then
\[
 2x^\top P x\le\delta(S)\Big(\sum_i x_i\Big)^2 .
\]
Indeed a cut with side sums $a,b$ contributes $4ab\le(a+b)^2$. Likewise $\sum_{ij}\lambda_i\lambda_j d(i,j)\le0$ for $\sum\lambda_i=0$, by summing $-2(\sum_{i\in A}\lambda_i)^2$ over cuts $A|A^c$. This is negative type for $d$, distinct from the weight-zero test on $d^2$.

\paragraph{Convexity under motion.}
If each labeled site moves along a constant-speed hyperbolic geodesic, $\wh$ is convex in time. First, its change is bounded by the sum of the displacements, since a change of splitting status requires a site to cross the cut. At a fixed time with noncollinear sites, retain one label at every extreme vertex. The retained labels stay in strict convex order for a small time interval. Their half-perimeter is a sum of convex distance functions divided by two by $\cat$ convexity. It agrees with $\wh$ at the given time and is a local lower bound. At a collinear time use an endpoint pair, or zero for a singleton. Thus the continuous function satisfies the midpoint convexity inequality at each time for all sufficiently small symmetric increments. If it exceeded a chord on $[a,b]$, subtract the chord and add $\epsilon(t-a)(t-b)$ for small positive $\epsilon$. A positive interior maximum would contradict strict local midpoint convexity. This argument uses the geometry of the moving sites.

\paragraph{Tensor restrictions.}
For a cut measure $\mu$ on fixed sites define, on nonzero tensors,
\[
 C_\mu(T)=\int\log_2\rk_A(T)\,\dd\mu(A)
\]
using the matrix flattening across each split. It is additive on products, monotone under local restrictions and degenerations, and unchanged by adding trivial legs with consistent cut weights. It gives the prescribed costs on products of labels. For the sitewise block sum of $m$ copies it increases by $\delta(S)\log_2 m$. A general spectral point requires
\[
 C(T\oplus U)=\delta(S)\log_2\big(2^{C(T)/\delta(S)}+2^{C(U)/\delta(S)}\big)
\]
on a positive-diameter set in this normalization. Integrated log ranks can fail this identity. For example, take two cuts of equal unit weight on three sites, isolating sites 1 and 2. The binary wires $13,23$ have rank profiles $(2,1)$ and $(1,2)$. Both costs equal one. The direct sum has profile $(3,3)$ and cost $2\log_2 3$ instead of three. Thus these cut computations certify restriction inequalities between label products, leaving extension to general tensors unresolved. Each individual three-site table is realized by the Euclidean triangle under \cite{open}. Compatibility across many such tables is a further requirement.

\subsection{A strict four-site comparison}
\begin{proposition}[The four-site gap]
Let $A,B,C,D$ be strictly convex in that cyclic order in $\HH^2$. Suppose their six labeled distances have a Euclidean realization, possibly planar. Write $\we$ for its width, $D_0$ for its diameter, and $m$ for the Euclidean distance between the closed segments $AC,BD$. Then
\[
 \wh-\we=\text{Euclidean weight of the split }AC\mid BD
 \ \ge\ \frac{m^3}{3D_0^2}>0 .
\]
\end{proposition}
\begin{proof}
For either cut measure, half the tour length $AB+BC+CD+DA$ minus the total splitting mass equals the mass of the alternating split. Every splitting cut crosses the tour twice except this one, which crosses it four times. In the hyperbolic realization the diagonals intersect, so its alternating mass is zero. Subtracting proves the identity. Equivalently the kernel of the six pair observations on the seven split weights is spanned by $(1,1,1,1,-1,-1,-1)$, singletons first. Indeed the three tour formulas determine all pair-split weights given the total, and each singleton equals the total less the triple mass of the other sites.

Suppose the Euclidean segments meet at parameters $s,t$. The parameters are interior since every triangle is strict. In $\HH^2$ let $P$ be at parameter $s$ on $AC$, $Q$ at $t$ on $BD$. For $Y=B,D$ strict convexity of squared distance gives
\[
 d(P,Y)^2<(1-s)d(A,Y)^2+s d(C,Y)^2-s(1-s)d(A,C)^2 .
\]
For clarity, if $u$ is arclength on $AC$ from the perpendicular foot and $r$ the distance to $Y$ at perpendicular height $h>0$, then $\cosh r=\cosh h\cosh u$. Differentiating gives $(r^2/2)''=1+(r\coth r-1)(1-(r')^2)>1$. Average the displayed inequalities with weights $1-t,t$ and apply the weak squared-distance comparison along $BD$, subtracting $t(1-t)d(B,D)^2$. The resulting right side is exactly the squared distance between the Euclidean interpolants. Their assumed coincidence would give $d(P,Q)^2<0$. This contradiction proves $m>0$.

The four Euclidean points lie in $\R^3$ after padding. Choose nearest points $a,b$ on $AC,BD$ and put $n=(b-a)/m$. The first variation along either segment gives $\langle n,y-x\rangle\ge m$ for $x\in AC,y\in BD$. For a uniform unit normal $u$ the separating interval of thresholds in this orientation therefore has length at least $(m-D_0\|u-n\|)_+$. The reverse orientation uses $-n$. Threshold measure times uniform spherical probability must be multiplied by two to normalize segments, since $\E|u_1|=1/2$. This gives the same projected range functional as Gaussian width by rotational invariance and the segment normalization. The chord distance $z=\|u-n\|$ has density $z/2$ on $[0,2]$. The two caps are disjoint since $m\le D_0$. Integration gives
\[
 4\int_0^{m/D_0}(m-D_0z)\,\frac z2\,\dd z=\frac{m^3}{3D_0^2} .
\]
\end{proof}

\paragraph{The determinant may vanish.}
On perpendicular hyperbolic axes through $O$ put $A,C$ at opposite unit distances, $B$ at distance one on the second axis and $D$ opposite $B$ at distance $t$. Define
\[
 h(u)=\sqrt{\arcosh(\cosh 1\cosh u)^2-1}.
\]
Since $\cosh^2 1>\cosh\sqrt2$ by the power series, $h(1)>1$. The increasing function $h$ vanishes at zero. Thus $h(1)-h(t)=1+t$ has a unique solution in $(0,1)$, about $0.06333863$. Place $A,C$ at $(-1,0),(1,0)$ and $B,D$ at $(0,h(1)),(0,h(t))$ in the Euclidean plane. Hyperbolic right triangles give precisely the same four side lengths, and the equation matches the remaining diagonal. The Euclidean point $D$ lies inside $ABC$. Thus $\CM=0$ while $\wh-\we=\sqrt{1+h(t)^2}-1>0$. This example explains the need to compare the full data.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.86,thick,line join=round]
\begin{scope}
\draw[gray!55] (0,0) circle(1);
\coordinate (A) at (-.761594,0);
\coordinate (B) at (0,.761594);
\coordinate (C) at (.761594,0);
\coordinate (D) at (0,-.063254);
\draw[gray!75] (A)--(B)--(C)--(D)--cycle;
\draw[sea,very thick] (A)--(C);
\draw[rust,very thick] (B)--(D);
\foreach \n/\o in {A/below left,B/above,C/below right,D/below}
\fill (\n) circle(.028) node[\o] {\small $\n$};
\node at (0,-1.23){\small Klein disk};
\end{scope}
\begin{scope}[xshift=3.55cm,yshift=-.45cm]
\coordinate (A) at (-1,0);
\coordinate (B) at (0,1.135914);
\coordinate (C) at (1,0);
\coordinate (D) at (0,.072575);
\draw[gray!75] (A)--(B)--(C)--(D)--cycle;
\draw[sea,very thick] (A)--(C);
\draw[rust,very thick] (B)--(D);
\foreach \n/\o in {A/below left,B/above,C/below right,D/above right}
\fill (\n) circle(.028) node[\o] {\small $\n$};
\node at (0,-.78){\small Euclidean plane};
\end{scope}
\end{tikzpicture}
\caption{The same six distances in two planes. The segments $AC$ and $BD$ meet on the left. On the right $D$ lies inside $ABC$ and the segments are disjoint. The Klein coordinates use the unit disk.}
\end{figure}

In addition, the hyperbolic diagonal sum is strictly larger than either opposite-side sum, by strict triangle inequalities through the crossing. A tree metric must have its largest two pairing sums equal, as is seen by inspecting the minimal subtree on four labels. Hence no tree metric matches even the six lengths here.

\section{Consequences for the complexity questions}
The average in Section 4 gives an exact geometric quantity to estimate if one seeks contraction. The Hilbert ceiling alone applies only to a subclass of metrics. In the framework of \cite{circuit}, the inequalities called ports compare averaged squared distances to edge energies. With a fixed sampling law on the vertices, the independent pair average is $2P$ and Proposition 10 bounds it between $2\Var$ and $4\Var$. This conversion preserves bounds up to constants. It supplies no uniform graph inequality without a further input. The hyperbolic calculation likewise compares two prescriptions for shared labels, without constructing a hyperbolic spectral system.

\section{Relationship to prior work}
The mass identity, character diagonalization, four-point cut representation, intrinsic volume formula and variance comparison have classical origins. The rank obstruction is a concrete minimal witness for a phenomenon discussed in \cite{ant,hex}. The square-root distortion calculation uses \cite{kuri} and the binary contraction criterion is already in \cite{hex}. Related work on Euclidean price systems includes \cite{sra,tomar,zhou}. We emphasize the geometric interpretation of the contraction average and the precise four-site comparison. We make no priority claim for elementary reformulations or for the underlying circuit results.

\section{Finite checks}
Direct summation for the binary ranks gives the coefficients in Section 6. For $n=2$ the bordered determinant is $314928$. Enumeration of the $\binom{15}4$ five-point sets containing zero, by exact positive-semidefiniteness tests on their anchored Gram matrices, gives 300 failures. For the displayed witness $\CM=4$. In a numerical comparison on 300 convex hyperbolic quadruples with nondegenerate Euclidean realizations, the two sides of the split identity agreed within $10^{-15}$ in absolute value. The seven weights were recovered from the Euclidean width and the lower-order data, so this tests arithmetic consistency rather than independently measuring the cut. These checks are examples and do not replace the proofs. The computations were done in Python, in exact rational arithmetic where stated. The script \texttt{anc/finite\_checks.py} in the source of this paper reproduces each of them using only the standard library; \texttt{anc/proof\_checks.py} contains further numerical checks of the proofs in Sections~4--9.

\section*{Acknowledgements and use of AI}
The question, the Berger and projective viewpoint, and the choice of what to pursue are the author's. Claude Opus 5.5 (Anthropic) carried out the computations, found or proved most of the elementary statements and drafted the earlier versions of this note. Codex (OpenAI, Astra 6.3) contributed the distortion results of Section~6, the argument behind the minimal witness, the four-site comparison of Section~9 with its planar example, and a review of an earlier version; it then prepared the present text, including several of its proofs, from that version. Claude added the material on Berger's universal space and the projective completion, the definition of the $\F_2$-quadrilaterals and the dictionary of Section~1. Claude also checked the proofs that Codex added, step by step and, where possible, by computer. The author has read and checked the geometric parts of the note (Sections 3--9): Berger's universal space and the distance form, the quadrilaterals, cross-ratios, characters and the square root of rank, inertia, and the hyperbolic comparison. The author has not checked the complexity-theoretic parts, which were checked only by Claude and Codex: the account of tensor prices and spectral points in Section~2, the correspondence with the hypotheses of the two proofs in the dictionary of Section~1, the corollary on contraction in Section~6.1, the paragraph on tensor restrictions in Section~9.1, and Section~10. Nor has the author studied the claimed proofs of VP $\ne$ VNP by Anthropic (Claude) and OpenAI on which the note relies. Neither proof has been refereed or independently verified; Anthropic's repository states that no human mathematician has checked its proof. The spectral and circuit manuscripts are cited as research preprints.

\end{document}